\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype,enumitem,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage[textwidth=152.5mm,textheight=230.3mm,top=33.6mm,headheight=14pt,headsep=9pt,footskip=18pt]{geometry}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{17365F}
\definecolor{accent}{HTML}{165DB3}
\hypersetup{pdftitle={Sliceness and signed crossings in paired odd pretzel knots},
  pdfsubject={Pretzel knots, concordance, and twisted Alexander polynomials},
  pdfauthor={Yukun Ge},colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent}
\title{Sliceness and signed crossings\\[3pt]in paired odd pretzel knots}
\author{Yukun Ge\\[2pt]{\small Dyson School of Design Engineering, Imperial College London}}
\date{}
\fancypagestyle{front}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{front}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}
    \vspace{8pt}
    {\large\@author\par}
  \endgroup
  \vspace{2pt}}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Del}{\widetilde\Delta}
\newcommand{\N}{\mathcal N}
\newcommand{\Ctop}{\mathcal C_{\mathrm{top}}}

\DeclareMathOperator{\im}{im}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\refdoi}[2]{\href{https://doi.org/#1}{#2}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt,parsep=0pt}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{circleplustext}{2A01}
\fi

\begin{document}
\maketitle
\begin{abstract}
\noindent
Consider pretzel knots with one odd parameter $b$ and $n$ pairs of
opposite odd parameters. For fixed $n\ge2$ and $b$, a set of tuples of
density one satisfies the following criterion for every ordering. The knot is
topologically slice if and only if the chords joining opposite parameters
are pairwise disjoint. Every such slice knot is ribbon. Keeping the signs of the endpoints gives a quotient of the oriented topological
concordance subgroup generated by the orderings. Its dimension over
$\F_2$ is $n(3^{n-1}-n)$. We give a computer-assisted proof that
$P(3,5,-3,-5,b)$ is topologically slice precisely for $b=-3$ and $b=5$.
We use twisted Alexander polynomials of three cyclic covers and
exact arithmetic in cyclotomic fields.
\end{abstract}

\section{Introduction}\label{sec:intro}
A pair of adjacent opposite parameters in a pretzel diagram admits a
ribbon move. In particular, if successive deletions of such pairs leave
a single parameter, the knot is ribbon
\cite[Proposition~2.1]{Lecuona}. The order matters. For example,
$P(3,-3,5,-5,7)$ is ribbon, whereas Herald, Kirk and Livingston
\cite[\S11]{HKL} obstructed sliceness of $P(3,5,-3,-5,7)$.
The two diagrams have the same parameters and the same ordinary
Alexander polynomial. We ask how much of the cyclic order can be
recovered from sliceness and, more generally, from concordance.

Fix $n\ge 2$ and an odd integer $b$. Let $a_1,\ldots,a_n$ be distinct
positive odd integers greater than one, with $a_i\ne |b|$. We call such tuples \emph{admissible}. For each cyclic ordering $w$ of
\[
 b,\quad +a_1,-a_1,\quad\ldots,\quad +a_n,-a_n
\]
write $K_w=P(w)$. Join the two occurrences of each absolute value $a_i$
by a chord. Two chords cross if their endpoints alternate.
A knot is topologically slice if it bounds a locally flat, properly
embedded disk in $B^4$.

\begin{mainthm}[Simultaneous sliceness criterion]\label{thm:A}
For fixed $n$ and $b$, the proportion of admissible ordered tuples with
$a_i\le H$ for which the following equivalences hold for every $w$
tends to one as $H\to\infty$.
\[
 \text{No chords cross}\ \Leftrightarrow\ K_w\text{ is ribbon}
 \ \Leftrightarrow\ K_w\text{ is smoothly slice}
 \ \Leftrightarrow\ K_w\text{ is topologically slice}.
\]
The same conclusion holds if $b$ varies independently over the odd
integers with $|b|\le H$.
\end{mainthm}

To see the ribbon implication, cut the circle at $b$ and take a shortest
interval between paired endpoints. If there are no crossings, any
endpoint strictly inside that interval has its partner there as well.
Minimality therefore makes the two endpoints adjacent. Induction
reduces the diagram to the single entry $b$. The last two forward implications are immediate.

\subsection{Density and specializations}
Write $\mathcal A_H$ for the admissible tuples in the box and
$\mathcal B_H$ for those admitting at least one topologically slice
ordering with a crossing. The assertion to prove is
$|\mathcal B_H|/|\mathcal A_H|\to0$. The denominator is asymptotic to
$(H/2)^n$ for fixed $b$ and to $H(H/2)^n$ for varying $b$. Each excluded equality removes a lower-dimensional set.
In one variable we likewise take relative density among the admissible
values up to $H$.

The restrictions on paired entries matter. In $P(5,1,3,-1,-3)$ the
chords cross, but flypes allow cancellation of $1$ and $-1$
\cite[\S2]{LW}. With repeated absolute values, a crossing in one
pairing can disappear in another. Theorem~\ref{thm:E} below treats
coincidences with the unpaired entry separately.

\begin{mainthm}[One varying pair]\label{thm:B}
Fix $j$, the odd integer $b$ and admissible entries $a_i$ for
$i\ne j$. For a set of positive odd $a_j$ of relative density one, every
ordering in which chord $j$ crosses another chord gives a knot that is
not topologically slice.
\end{mainthm}

For example, fixing odd $a,b$ with $a>1$ and $a\ne|b|$ gives a
density-one obstruction for $P(a,c,-a,-c,b)$ as $c$ varies over positive
odd integers. A density-one assertion in the whole box alone would
give no control over this particular line.

\subsection{Signed crossings and oriented concordance}
Read the cyclic order in the order of the twist regions of the
standard diagram, orienting the upper and lower connecting arcs to
the right. The parity assumptions make these choices compatible.
Let $I_i$ be the open arc from $+a_i$ to $-a_i$ in this order. Set
\[
 v_{ij}=\mathbf 1_{\{+a_j\in I_i\}}-\mathbf 1_{\{-a_j\in I_i\}}
 \quad (j\ne i),\qquad v_i=(v_{ij})_{j\ne i}.
\]
Thus $v_{ij}=-v_{ji}$, and $v_{ij}\ne0$ precisely when $i$ and $j$
cross. For every $i$ and every nonzero $v\in\{-1,0,1\}^{n-1}$ take an
independent basis element $e_{i,v}$ over $\F_2$. Write $V_n$ for their
span, put $e_{i,0}=0$, and set
\[
 z(w)=\sum_{i=1}^{n}e_{i,v_i(w)}.
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,font=\small]
\foreach \offset/\mode/\first/\second/\third/\pairval in
{0/0/{+a_2}/{-a_2}/{-a_1}/{(0,0)},
 4.8/1/{+a_2}/{-a_1}/{-a_2}/{(1,-1)},
 9.6/2/{-a_2}/{-a_1}/{+a_2}/{(-1,1)}}{
 \begin{scope}[shift={(\offset,0)}]
 \draw[black!40,line width=.65pt] (0,0) circle (1.03);
 \ifnum\mode=0
  \draw[ink,line width=1pt] (162:1.03)--(18:1.03);
  \draw[accent,line width=1pt] (234:1.03)--(306:1.03);
 \else
  \draw[ink,line width=1pt] (162:1.03)--(306:1.03);
  \draw[accent,line width=1pt] (234:1.03)--(18:1.03);
 \fi
 \foreach \angle/\txt/\pos in {90/b/above,162/{+a_1}/left,234/{\first}/below left,
     306/{\second}/below right,18/{\third}/right}{
  \fill[ink] (\angle:1.03) circle (1.55pt);
  \node[\pos,inner sep=2.3pt] at (\angle:1.03) {$\txt$};
 }
 \node at (0,-1.68) {$\pairval$};
 \end{scope}
}
\end{tikzpicture}
\caption{\small Read counterclockwise from $b$. The labels below the
diagrams are $(v_{12},v_{21})$. Interchanging $+a_2$ and $-a_2$ in
the middle diagram reverses both signs and preserves the crossing graph.}
\label{fig:chords}
\end{figure}

\begin{mainthm}[A concordance quotient]\label{thm:C}
For a density-one set of tuples as in Theorem~\ref{thm:A}, let
$\Gamma\subset\Ctop$ be the subgroup of the oriented topological
concordance group generated by these orderings. The assignment
$[K_w]\mapsto z(w)$ induces a homomorphism $\Gamma\to V_n$ with
\[
 \dim_{\F_2}\im z=n(3^{n-1}-1)-n(n-1)=n(3^{n-1}-n).
\]
\end{mainthm}

For nine strands the dimension is $92$. This counts independent
coordinates in the quotient and makes no assertion about torsion in
$\Gamma$. For five strands the last two diagrams of
Figure~\ref{fig:chords} have different images on the density-one set.
Orientation is essential to the formulation of Theorem~\ref{thm:C}.
Reversing the order while retaining the diagram convention may reverse
the orientation of the knot. Sliceness itself is independent of that choice.

\subsection{Polynomial families}
\begin{mainthm}[Polynomial specializations]\label{thm:D}
Fix $b$ and let $a_i=P_i(T)$ for nonconstant $P_i\in\Z[T]$. Suppose that
the set of positive integers $T$ giving admissible tuples has positive
density. Assume that for every nonempty $J\subseteq\{1,\ldots,n\}$ and
every choice of signs $\varepsilon_j$, the rational function
\[
 L(T)=\sum_{j\in J}\frac{\varepsilon_j}{P_j(T)}
\]
is nonconstant. Then, for a set of relative density one among these
$T$, the equivalences of Theorem~\ref{thm:A} hold for every ordering.
\end{mainthm}

For instance, $P_i(T)=T+2i$ satisfies the hypothesis because its
reciprocals have distinct poles. In this example the admissible values
include all sufficiently large positive odd $T$.

\subsection{Five strands with a varying unpaired entry}
The next result concerns every odd $b$, including $b=\pm1$ and
$b=\pm3,\pm5$. Only the unpaired entry varies.

\begin{mainthm}[Five-strand classification]\label{thm:E}
For each odd integer $b$, let $K_b=P(3,5,-3,-5,b)$. Then
\[
 \begin{aligned}
 K_b\text{ is topologically slice}
   &\iff K_b\text{ is smoothly slice}\\
   &\iff K_b\text{ is ribbon}\\
   &\iff b\in\{-3,5\}.
 \end{aligned}
\]
\end{mainthm}

\begin{mainthm}[Finiteness in two residue classes]\label{thm:F}
Fix positive odd integers $a,c$ satisfying
$a\equiv3\pmod{1751}$ and $c\equiv5\pmod{1751}$.
Only finitely many odd integers $b$ make $P(a,c,-a,-c,b)$
topologically slice.
\end{mainthm}

\subsection{Relation to earlier work and outline}
Lecuona \cite[Conjecture~2.4]{Lecuona} asked whether the adjacent
cancellation algorithm detects every ribbon pretzel knot whose
parameters all have absolute value greater than one. Bryant
\cite[Corollary~2]{Bryant} showed that a smoothly slice odd five-strand
pretzel knot without single twists is a mutant of a ribbon knot.
Our question concerns the given ordering. Theorems~\ref{thm:A}--\ref{thm:D}
address large sets of tuples. They leave open a pointwise
classification for arbitrary paired odd parameters.

Sections~\ref{sec:cover}--\ref{sec:density} prove
Theorems~\ref{thm:A}--\ref{thm:D} by combining twisted Alexander
polynomials with Hilbert irreducibility. Sections~\ref{sec:five}
and~\ref{sec:cases} prove Theorem~\ref{thm:E} by exact computation.
Section~\ref{sec:finite} proves Theorem~\ref{thm:F} using curves of
genus at least two. This last argument gives no effective list of exceptions.
\section{Cyclic covers and the twisted polynomial}\label{sec:cover}

Let $X$ be the exterior of a knot $K$, let $\pi=\pi_1(X)$ and fix a
positive meridian $\mu$. Write $X_p$ for the $p$-fold cyclic cover and
$Y=\Sigma_p(K)$ for its branched filling. Let $H_Y=H_1(Y;\Z)$ and
let $T$ be the deck transformation induced by conjugation by $\mu$.
For now $p,q$ are distinct odd primes with $p\mid q-1$.
Put $E=\Q(\zeta_q)$ and give $E[t^{\pm1}]$ the involution $*$
which conjugates the coefficients and sends $t$ to $t^{-1}$.
We write $\doteq$ for equality up to a unit. Thus $U$ is a
\emph{norm up to a unit} if
\[
 U=ct^jFF^*,\qquad c\in E^\times,\quad j\in\Z,\quad
 F\in E[t^{\pm1}].
\]

We use the obstruction of Kirk and Livingston \cite{KL} in the
form of \cite[Theorem 2.3]{Miller}. If $K$ is topologically slice,
the linking form on $H_Y$ has a $T$-invariant metabolizer
$M=M^\perp$. For every nonzero character $\chi\colon H_Y\to\F_q$
vanishing on this same $M$, the reduced twisted Alexander polynomial
$\Del_\chi(t)$ is a norm up to a unit. The obstruction also applies
when the cover has prime-power degree relatively prime to the odd
prime $q$.

\subsection{Meridians and characters}

Let $d_0,\ldots,d_{N-1}$ be the odd parameters in their cyclic order,
where $N=2n+1$. Subscripts on twist boxes and bridges are taken modulo
$N$. Write $x_i$ for the meridians of the upper bridges. Reading
downward, the top pair at box $i$ is $(x_i,x_{i+1}^{-1})$. Figure~\ref{fig:twist}
fixes our conventions. The sign of a twist is read in the downward braid,
independently of the knot orientation. The positive generator acts by $(A,B)\mapsto(ABA^{-1},A)$. Its square conjugates
both entries by $AB$. Set
\[
 h_i=(d_i-1)/2,\qquad P_i=x_ix_{i+1}^{-1},\qquad
 R_i=P_i^{h_i}x_iP_i^{-h_i}.
\]
The lower right entry is $R_i$ and the lower left is $R_{i-1}^{-1}$
by the bridge identification. The crossing action preserves the
product of the entries. Thus $R_{i-1}^{-1}R_i=P_i$, or equivalently
$R_ix_{i+1}=R_{i-1}x_i$. Introducing their common value gives
\[
 \pi=\langle x_0,\ldots,x_{N-1},w_0\mid R_ix_{i+1}=w_0\
                  (0\le i<N)\rangle .
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm, font=\small, line cap=round,
  arcpath/.style={line width=1.15pt},
  overpass/.style={preaction={draw=white,line width=4.7pt,shorten <=4pt,shorten >=4pt}},
  flow/.style={postaction={decorate},decoration={markings,
    mark=at position #1 with {\arrow{Stealth[length=5.8pt,width=4.8pt]}}}}]
  \begin{scope}[shift={(0,0)}]
    \node[ink] at (0,1.87) {\textbf{(a)}\enspace Braid generator};
    \draw[arcpath,ink,flow=.17]
      (.76,1.10) .. controls (.76,.12) and (-.76,-.12) .. (-.76,-1.10);
    \draw[arcpath,accent,overpass,flow=.17]
      (-.76,1.10) .. controls (-.76,.12) and (.76,-.12) .. (.76,-1.10);
    \node[above,accent] at (-.76,1.10) {$A$};
    \node[above,ink] at (.76,1.10) {$B$};
    \node[below,ink] at (-.76,-1.10) {$ABA^{-1}$};
    \node[below,accent] at (.76,-1.10) {$A$};
  \end{scope}
  \draw[ink!23] (2.70,1.52)--(2.70,-1.48);
  \begin{scope}[shift={(6.54,0)}]
    \node[ink] at (0,1.87) {\textbf{(b)}\enspace Oriented twist region $i$ \;($d_i=3$)};
    \draw[arcpath,accent,flow=.44] (-2.76,1.02)--(-1.05,1.02)
        .. controls (-.77,1.02) and (-.61,1.02) .. (-.61,.78);
    \draw[arcpath,ink,flow=.61] (.61,.78)
        .. controls (.61,1.02) and (.77,1.02) .. (1.05,1.02)--(2.76,1.02);
    \draw[arcpath,ink,flow=.44] (-2.76,-1.02)--(-1.05,-1.02)
        .. controls (-.77,-1.02) and (-.61,-1.02) .. (-.61,-.78);
    \draw[arcpath,accent,flow=.61] (.61,-.78)
        .. controls (.61,-1.02) and (.77,-1.02) .. (1.05,-1.02)--(2.76,-1.02);
    \draw[arcpath,ink] (.61,.78) .. controls (.61,.54) and (-.61,.50) .. (-.61,.26);
    \draw[arcpath,accent,overpass] (-.61,.78) .. controls (-.61,.54) and (.61,.50) .. (.61,.26);
    \draw[arcpath,accent] (.61,.26) .. controls (.61,.02) and (-.61,-.02) .. (-.61,-.26);
    \draw[arcpath,ink,overpass] (-.61,.26) .. controls (-.61,.02) and (.61,-.02) .. (.61,-.26);
    \draw[arcpath,ink] (.61,-.26) .. controls (.61,-.50) and (-.61,-.54) .. (-.61,-.78);
    \draw[arcpath,accent,overpass] (-.61,-.26) .. controls (-.61,-.50) and (.61,-.54) .. (.61,-.78);
    \node[above,accent] at (-1.78,1.05) {$x_i$};
    \node[above,ink] at (1.78,1.05) {$x_{i+1}^{-1}$};
    \node[below,ink] at (-1.78,-1.05) {$R_{i-1}^{-1}$};
    \node[below,accent] at (1.78,-1.05) {$R_i$};
    \node[accent] at (-1.78,.51) {$U_i$};
    \node[ink] at (1.78,.51) {$U_{i+1}$};
  \end{scope}
\end{tikzpicture}
\caption{\small Meridians and Fox variables. In (a) both strands are read
downward. In (b) arrows follow the knot. The four outer labels give the
meridian entries read downward, so an upward strand carries an inverse.
The Fox columns correspond to $U_j=\mathrm d x_j$ for the positive
bridge meridians.}
\label{fig:twist}
\end{figure}

The subgroup for $X_p$ is $\pi'\rtimes\langle\mu^p\rangle$.
Abelianizing and then killing $\mu^p$ in the filling gives
\[
 H_Y=(\pi'/\pi'')/(T^p-1)(\pi'/\pi'').
\]
For $h\in\pi'$ let $[h]$ denote its class in $H_Y$. On the
rank-one right module over $E[t^{\pm1}]$ for the cover, the element
$h\mu^{p\ell}$ acts by $\zeta_q^{\chi([h])}t^\ell$. Induce to $\pi$
using the right coset representatives $1,\mu,\ldots,\mu^{p-1}$.
Then $\mu$ acts by the matrix $S$ with ones on the superdiagonal,
$t$ in the lower left corner and zeros elsewhere. We have $S^p=tI$,
and $h$ acts in coordinate $k$ by $\zeta_q^{\chi(T^k[h])}$.
By associativity of tensor product, the complex obtained by tensoring
the induced module with the chains of the universal cover is the
original twisted complex for $X_p$ \cite[Theorem 7.1]{HKL}.
The same construction works for mixed characters and for any
covering degree $m\ge2$, with $X_m$ and $\Sigma_m(K)$ defined
by replacing $p$ with $m$. For a nonzero character we use the
reduced order $\Del_\chi$, obtained by dividing the order of
the twisted first homology by $t-1$ \cite[Definition~8.5]{HKL}.
We take the order of a module of positive rank to be zero.
The next lemma justifies the division independently of sliceness.

\begin{lem}[The factor $t-1$]\label{lem:reduced-divisibility}
Let $m\ge2$ and let $\chi\colon H_1(\Sigma_m(K);\Z)\to\F_q$ be nonzero.
Write $R=E[t^{\pm1}]$ and let $R_\chi$ be the rank-one system on $X_m$
with action $h\mu^{m\ell}\mapsto\zeta_q^{\chi([h])}t^\ell$ for $h\in\pi'$.
If $H_1(X_m;R_\chi)$ is torsion over $R$, its order is divisible by $t-1$.
\end{lem}

\begin{proof}
Put $V=R_\chi/(t-1)R_\chi$. The boundary torus of $X_m$ has generators
lifting $\mu^m$ and the preferred longitude. The first bounds a disk
in the branched filling. The longitude bounds a Seifert surface in $X$.
Every loop on this surface has linking number zero with $K$, as one
sees by pushing it off the surface. Thus the surface lifts to $X_m$,
bounding a lift of the longitude. Hence $V$ is trivial on the boundary.

Some $h\in\pi'$ satisfies $\chi([h])\ne0$, since $\mu^m$ is killed in
the filling. Thus $V$ is nontrivial and $H_0(X_m;R_\chi)=0$ since
$\zeta_q^{\chi([h])}-1$ is a unit. Poincar\'e--Lefschetz duality gives
$H_3(X_m,\partial X_m;V)=0$ since the dual system has no invariants.
The exact sequence of the pair gives $H_3(X_m;V)=0$ and an injection
$H_2(\partial X_m;V)\cong E\hookrightarrow H_2(X_m;V)$.
As $H_0(X_m;V)=0$ and the Euler characteristic is zero,
$H_1(X_m;V)\ne0$. The coefficient sequence for multiplication by $t-1$
identifies this group with $H_1(X_m;R_\chi)/(t-1)H_1(X_m;R_\chi)$.
The claim follows from the structure theorem over $R$.
\end{proof}

We return to degree $p$.
Suppose now that $\chi(Tv)=\lambda\chi(v)$, where $\lambda\in\F_q^\times$
has order $p$. Put
\[
 D(y)=\operatorname{diag}\bigl(\zeta_q^{\lambda^k y}\bigr)_{0\le k<p}.
\]
Since $SD(y)S^{-1}=D(\lambda y)$, the representation is
$\rho(h\mu^j)=D(\chi([h]))S^j$. In particular
$\rho(x_i)=D(y_i)S$. Conversely, in any representation of this form
on the meridians, taking the first diagonal exponent on $\pi'$ gives
a character factoring through $H_Y$ with eigenvalue $\lambda$.
Conjugation by $D(c)$ translates all $y_i$ by $(1-\lambda)c$.
A common translation by $u$ adds $(1+\lambda)u$ to the exponent
of the diagonal factor in $\rho(w_0)$. As $\lambda\ne\pm1$, there is
a unique translation giving $\rho(w_0)=S^2$. If the character is zero,
all $x_ix_j^{-1}$ have trivial image, so the labels are constant and
their normalization is zero. Applying this to differences gives a
bijection between normalized solutions and eigencharacters.

Define
\[
 f_d(s)=\frac{1+d+(1-d)s}{2},\qquad g_d(s)=f_{-d}(s).
\]
The exponent for $P_i$ is $y_i-y_{i+1}$. The diagonal factor for $R_i$
has exponent $y_i+h_i(1-\lambda)(y_i-y_{i+1})$, and multiplying by
$x_{i+1}$ adds $\lambda y_{i+1}$. The normalized relations therefore read
\begin{equation}\label{eq:labels}
 f_{d_i}(\lambda)y_i+g_{d_i}(\lambda)y_{i+1}=0.
\end{equation}

Distinguish one pair $\pm a_i$, called the \emph{anchor}, and suppose
$g_{a_i}(\lambda)=0$ while $f_d(\lambda)g_d(\lambda)\ne0$ at every
other box except the opposite endpoint $-a_i$. At $+a_i$ the left
label is forced to be zero, and at $-a_i$ the right label is zero.
All labels on the complementary arc are then zero. Between $+a_i$
and $-a_i$ one may choose one bridge label freely and propagate it
uniquely in both directions by \eqref{eq:labels}. Thus the space
is one-dimensional. For a nonzero solution, call the segment from
$+a_i$ to $-a_i$, including the two endpoint boxes, the
\emph{active segment}. The two labels at each of its boxes differ
since $f_d(\lambda)+g_d(\lambda)=1+\lambda\ne0$. Replacing $\lambda$
by $\lambda^{-1}$ reverses the roles of the endpoints and selects
the complementary arc.

\subsection{The deleted Fox matrix}\label{sec:fox}

In box $k$ abbreviate $D=D(y_k-y_{k+1})$, $h=h_k$ and $R=\rho(R_k)$.
Evaluate $L_h(D)=(1-D^h)/(1-D)$ as a Laurent polynomial, including
for $h<0$ and $D=I$. Write $U_k=\mathrm d x_k$ and $V=\mathrm d w_0$.
The left Fox rules $\mathrm d(uv)=\mathrm d u+\rho(u)\mathrm d v$
and $\mathrm d(u^{-1})=-\rho(u)^{-1}\mathrm d u$ give
\begin{equation}\label{eq:fox}
 D^hU_k+RU_{k+1}-V+(I-R)L_h(D)(U_k-DU_{k+1})=0.
\end{equation}
We use row vectors with matrices acting on the right. Delete a
meridian column block from the Fox matrix, writing $F_{\rm del}$
for the remaining matrix and $P(t)$ for its determinant.

For a nonzero solution, $I-D$ is invertible at an active box, so
the twisted $H_0$ vanishes. On the deleted summand the first boundary
has matrix $L=D(y_i)S-I$ for some $i$. Since
$\sum_{k=0}^{p-1}\lambda^k=0$, we have $\det L\doteq t-1$.
Projection off the deleted summand gives an exact sequence
\[
 0\longrightarrow H_1\longrightarrow\operatorname{coker}F_{\rm del}
 \longrightarrow\operatorname{coker}L\longrightarrow0.
\]
Indeed the first boundary induces the right arrow, which is onto
since $H_0=0$. A vector mapping to zero lifts to a cycle by restoring
the deleted coordinate, uniquely since $L$ is injective. Passing
to boundaries gives the kernel claimed. The presentation complex
suffices to compute this $H_1$ since its universal cover is simply
connected. If $P(t)\ne0$, the middle module is torsion,
hence so is $H_1$. Taking orders and applying
Lemma~\ref{lem:reduced-divisibility} gives
\[
 P(t)\doteq(t-1)^2\Del_\chi(t).
\]
One factor comes from the deletion and one from the reduction.
If $P(t)=0$, the sequence gives $H_1$ positive rank and the same
identity holds with both sides zero.

\subsection{A polynomial family on each residue class}

Fix all parameter residues modulo $q$ and choose one nonzero
normalized solution. On the active segment $D^q=I$ and $I-D$ is
invertible. Hence $L_{h+q}(D)-L_h(D)=D^hL_q(D)=0$. The entire
row \eqref{eq:fox} depends only on $h\bmod q$, so we can fix any
odd representative for each active parameter, including both
endpoints. On the complementary segment $D=I$ and $L_h(I)=hI$.
Keep the actual parameters there as variables $\mathbf X$, with
the same variable and opposite signs for the two ends of a pair.
If the ends lie in different segments, only one end retains a
variable. We obtain a determinant in
$\Z[\zeta_q,1/2][\mathbf X,t]$ that agrees with the original one
at every odd tuple in the given residue class.

\section{Signed rows and specialization}\label{sec:special}

\subsection{Reduction at the cyclotomic prime}

Reduce the coefficients modulo $\mathfrak p=(1-\zeta_q)$, leaving
the variables free. Now $D=I$ in \eqref{eq:fox}, but the active
parameters are still fixed and the others remain variables.
For the resulting list $d$ put
\[
 \Delta_d(s)=\frac{\prod_k f_{d_k}(s)+\prod_k g_{d_k}(s)}{1+s},
 \qquad (\N_p F)(t)=\prod_{s^p=t}F(s).
\]
The numerator vanishes at $-1$ since $N$ is odd. We claim that
\begin{equation}\label{eq:reduction}
 \overline P(t)\doteq(\N_p\Delta_d)(t),
\end{equation}
where the bar denotes reduction modulo $\mathfrak p$.

Diagonalize $S$ over a splitting field of $s^p-t$. In each eigenspace
the scalar row has entries $f_{d_k}(s),g_{d_k}(s),-1$.
If $C_i$ denote the meridian columns and $W$ the common column, then
$\sum_i C_i=-(1+s)W$. Consequently the deleted determinant equals,
up to sign, the determinant of the meridian columns divided by $1+s$.
The only terms in the latter expansion are the identity and the long
cycle, both with positive sign. Multiplying the scalar determinants
over the eigenvalues gives \eqref{eq:reduction}.

For the ordinary representation $x_i\mapsto s$, $w_0\mapsto s^2$,
the deleted boundary entry $s-1$ divides every entry of the first
boundary. The remaining coordinates freely parametrize its kernel,
so deleting that column gives a square presentation of the Alexander
module. The same scalar calculation therefore gives the ordinary
Alexander polynomial $\Delta_d$ for the actual list of parameters.

Each full pair $u,-u$ contributes the factor $f_u g_u$ to $\Delta_d$.
It is a norm up to a unit since $g_u(s)=s f_u(s^{-1})$. The operation
$\N_p$ commutes with the involution, since inversion bijects
the roots over $t$ with those over $t^{-1}$. If $b$ varies, we now specialize
it to its residue $b_0$. All the polynomials obtained from the lists
are nonzero since $\Delta_d(1)=1$. This argument also works after
specializing every variable to its prescribed residue. Thus the
reduced determinant, and hence $P(t)$ itself, is nonzero at every
integral point in the prescribed classes.

\subsection{The residues and the signed row}\label{sec:residues}

From now on in this section, write $x_j=a_j\bmod q$ for the
residues of the magnitudes and $b_0=b\bmod q$. In addition to the anchor
condition, assume
\[
 x_j,b_0\ne0,\qquad x_j\ne\pm1,\qquad
 x_j\ne\pm x_\ell\ (j\ne\ell),\qquad x_j\ne\pm b_0.
\]
We allow $b_0=\pm1$. Let $v=v_i$ be the signed row of the anchor
and $J=\{j:v_j\ne0\}$. Both ends of a pair disjoint from the anchor
chord are fixed together or retain their variables together.
After extracting all full pairs the remaining factor is
\[
 R_v(s)=\Delta_{(b_0,\,(v_jx_j,-v_jX_j)_{j\in J})}(s).
\]
For the reciprocal eigenvalue it is $R_{-v}$, and $R_0=1$.
For instance, if $v_j=1$, then $+x_j$ is fixed and $-X_j$ is free.
Keep just $X_j$ free by setting $X_\ell=x_\ell$ for $\ell\ne j$.
Extracting the resulting full pairs and expanding the three remaining
entries gives, for $\varepsilon=v_j=\pm1$,
\begin{equation}\label{eq:quadratic}
 m_\varepsilon(X_j)(s-1)^2+s,\qquad
 4m_\varepsilon(X)=1-x_jX+\varepsilon b_0(x_j-X).
\end{equation}
Its discriminant $1-4m_\varepsilon$ is linear and nonconstant since
$x_j+\varepsilon b_0\ne0$. Thus it is not a square in
$\overline{\F}_q(X)$.

\begin{lem}\label{lem:rows}
Over $k=\overline{\F}_q$, the polynomials $R_v$ for nonzero rows
are irreducible and reciprocal in $k(\mathbf X)[s]$. Distinct
nonzero rows give nonassociate elements of $k(\mathbf X)[s^{\pm1}]$.
\end{lem}
\begin{proof}
Fix $j\in J$ and work first over $k(s)$. Let
\[
 A=f_{b_0}\prod_{\ell\in J}f_{v_\ell x_\ell}
            \prod_{\ell\in J\setminus\{j\}}f_{-v_\ell X_\ell},
\]
and obtain $B$ by replacing every $f$ by $g$. Then
\[
 R_v=\frac{A+B}{2}-v_j X_j\frac{1-s}{2(1+s)}(A-B).
\]
The two linear polynomials in any one of the remaining variables
are coprime. Thus $A$ and $B$ are coprime in the polynomial ring
in those variables, and so are $A+B$ and $A-B$. The coefficient
of $X_j$ is nonzero by \eqref{eq:quadratic}. Gauss's lemma gives
irreducibility in $k(s)[\mathbf X]$.

To exclude a factor in $k[s]$ alone, first take $s_0\ne\pm1$.
The fixed factors in $A$ and $B$ cannot both have vanishing product
at $s_0$, since two fixed parameters would then be opposites or
one would be zero. Each remaining variable factor is a nonzero
polynomial there. Moreover the two linear polynomials in $X_j$
are linearly independent at $s_0$, so $R_v(s_0)$ is not identically
zero. We have $R_v(1)=1$ and at $s=-1$ setting all $X_\ell=x_\ell$
gives $\prod_{\ell\in J}(-x_\ell^2)\ne0$. This proves primitivity
over $k[s]$. Since $R_v$ depends on $s$ by \eqref{eq:quadratic},
Gauss's lemma now gives irreducibility over $k(\mathbf X)$.
Reciprocity follows from $g_d(s)=s f_d(s^{-1})$.

The variables occurring in $R_v$ recover $J$. If two rows with
the same support differ in position $j$, the two coefficients $m$
in \eqref{eq:quadratic} differ by $\pm b_0(x_j-X_j)/2\ne0$ and the
extracted full pairs are identical. The polynomials are distinct.
Their constant terms in $s$ are nonzero and their values at $1$
are both $1$, so they cannot differ by a Laurent unit.
\end{proof}

After reduction the involution fixes the coefficients. We extend it
to $k(\mathbf X)$ by the identity and let it invert the Laurent
variable. Call a Laurent polynomial self-reciprocal if it is
associate to its image under this involution.

\begin{lem}\label{lem:product}
If $F\in k(\mathbf X)[s^{\pm1}]$ is nonzero and self-reciprocal
and $\N_p F$ is a norm up to a unit, then every self-reciprocal
irreducible factor of $F$ has even multiplicity.
\end{lem}
\begin{proof}
Since $p$ is odd, the nonidentity $p$th roots of unity come in
distinct inverse pairs. Substitution gives
\[
 (\N_p F)(s^p)=F(s)
 \prod_{\{\omega,\omega^{-1}\},\,\omega^p=1,\,\omega\ne1}
             F(\omega s)F(\omega^{-1}s).
\]
Each pair contributes a norm up to a unit by reciprocity. The left
side is also a norm up to a unit after substitution. Taking the
multiplicity of any self-reciprocal prime proves the assertion.
Conversely, in a self-reciprocal polynomial all distinct reciprocal
partners have equal multiplicities. If the self-reciprocal primes
also have even multiplicity, splitting the factors gives a norm
up to a unit.
\end{proof}

\subsection{Descent of norm relations}

Extend $*$ to $E(\mathbf X)$ by fixing the variables. The Gauss
valuation at $\mathfrak p$ is invariant under $*$. Suppose
$U=ct^jFF^*$ has integral coefficients for this valuation and
nonzero reduction. Rescaling $F$ to have minimum coefficient
valuation zero and adjusting $c$ makes $c$ a unit by multiplicativity
of the Gauss valuation. Thus the reduction is still a norm up to a
unit, even if the degree drops. When $b$ varies, apply the same
argument at $b-b_0$ after reduction. Equation~\eqref{eq:reduction}
ensures nonvanishing at each step.

Consider a product of deleted determinants for nonzero characters
with the same eigenvalue, allowing different orderings of the
parameters. If the product is a norm up to a unit over $E(\mathbf X)$,
then by \eqref{eq:reduction} we can remove the norms from full pairs
and conclude that $\N_p(\prod R_v)$ is a norm up to a unit.
Indeed subtracting the multiplicities of a norm preserves both
parity on fixed primes and equality on paired primes.
By Lemmas~\ref{lem:product} and~\ref{lem:rows} each nonzero row
occurs an even number of times. For the reciprocal eigenvalue all
rows change sign simultaneously, with the same conclusion.

\subsection{Simultaneous specialization}

\begin{lem}\label{lem:specialization}
Fix $p,q$ and the residue tuple. Use the same $d$ free variables
for the finite family of determinants from all orderings, both
eigenlines and all nonzero multiples. Outside
$O(H^{d-1/2}\log H)$ integral points of $[-H,H]^d$, every product
of these determinants with arbitrary nonnegative multiplicities
is a norm up to a unit after specialization if and only if it is
one over $E(\mathbf X)$. The implied constant may depend on the
family.
\end{lem}
\begin{proof}
Factor the determinants over $E(\mathbf X)[t^{\pm1}]$, retaining
each distinct monic irreducible factor with nonzero constant term
and its monic associate under $*$. Exclude the zeros of denominators,
scalar factors, leading and trailing coefficients, discriminants
and resultants of distinct factors. The excluded sets are contained
in a finite union of proper hypersurfaces, accounting for
$O(H^{d-1})$ integral points.

We explain the reduction to Hilbert irreducibility over the rational
integers. For a monic factor $L$ and a root $\theta$, choose an integer
$u$ such that $\theta+u\zeta_q$ generates
$E(\mathbf X,\theta)$ over $\Q(\mathbf X)$. Only finitely many
$u$ can make the values under two different embeddings coincide.
The minimal polynomial is
\[
 \prod_{\sigma\in\operatorname{Gal}(E/\Q)}
              (\sigma L)(t-u\sigma(\zeta_q)).
\]
If $L$ becomes reducible over $E$ at an integral specialization,
the same product formed with a proper monic factor gives a proper
rational factor of the specialized minimal polynomial. Exclude
the poles and discriminant zeros of this shifted minimal polynomial
as well. A specialization preserving the
Galois group as a permutation group preserves transitivity on
the roots. The quantitative Hilbert irreducibility theorem
\cite[Theorem 1.2]{Zywina} therefore bounds the exceptional set by
$O(H^{d-1/2}\log H)$. The same bound holds for the union over
our finite list.

At the remaining points all irreducibles stay irreducible and
distinct, and specialization preserves the involution on their
associate classes. A norm up to a unit is characterized by even
multiplicity on each fixed class and equal multiplicities on each
two-element orbit. These conditions are preserved in both
directions for every choice of multiplicities.
\end{proof}

\begin{cor}\label{cor:parity}
At every remaining integral point in the prescribed odd residue
classes, if a product of deleted determinants for nonzero characters
on the same eigenline is a norm up to a unit, each nonzero signed
row of the anchor occurs with even multiplicity in that product.
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:specialization} and then descend the resulting
norm relation as above. The exceptional set was chosen using only
the finite list of determinants, so the number of summands in a
concordance relation need not be bounded in advance.
\end{proof}
\section{Concordance relations and density}\label{sec:density}

\subsection{A reciprocal pair and the metabolizer}\label{sub:metabolizer}

Fix an index $i$ and residues as in Section~\ref{sec:special}, with
$g_{a_i}(\lambda)=0$. Work at an integral specialization outside the
exceptional set of Lemma~\ref{lem:specialization}. Consider a
topologically slice connected sum of copies of the $K_w$ and their
concordance inverses. Count repetitions separately, and assign to an
inverse the row of the original summand.

\begin{lem}[Connected sums and concordance inverses]\label{lem:sum}
Let $K=J_1\mathbin{\#}\cdots\mathbin{\#}J_r$, where each $J_j$ is an
ordering $K_{w_j}$ or its concordance inverse. Let $\chi$ be a nonzero
eigencharacter of the $p$-fold branched cover of $K$ with eigenvalue
$\lambda$ or $\lambda^{-1}$. Write $\chi_j$ for its restriction to the
$j$th summand and $P_j$ for the corresponding meridian-deleted
determinant on $K_{w_j}$, including when $\chi_j=0$. Then
\[
 (t-1)^2\Del_\chi(t)\doteq\prod_{j=1}^r P_j(t).
\]
For $\chi_j=0$ the factor $P_j$ is a nonzero norm up to a unit.
\end{lem}

\begin{proof}
The branched cover splits along the lifts of the summing spheres,
each a sphere since the branch set meets it in two points.
This gives a $T$-equivariant direct sum on first homology, orthogonal
for the linking form. Reflection of the ambient sphere and reversal
of the knot orientation together preserve the positive meridian.
Thus the identification with the exterior of a concordance inverse
preserves $T$ and $t$ and transports the character and the Fox
calculation, while reversing the sign of the linking form.

The exterior group is the free product of the summand groups
amalgamated over the positive meridian. Use a bridge meridian in each
presentation as this common generator. Its image has the form $D_jS$
with $D_j$ constant diagonal and $\det D_j=1$, since the sum of the
powers of a nontrivial $p$th root in $\F_q$ is zero. If its diagonal
entries are $d_k$, the recursion $c_{k+1}=c_kd_k$, starting at $c_0=1$,
is cyclic. With $C=\operatorname{diag}(c_k)$ this gives
$C(D_jS)C^{-1}=S$. Since $C$ commutes with the diagonal image of
the commutator subgroup, the resulting action is the restriction of
the representation induced by $\chi$. The change of basis affects
the deleted determinant only by a unit.

After identification of the generators, deleting the common column
block leaves a block diagonal matrix with determinants $P_j$.
Since $\chi$ is nonzero on at least one summand, the twisted $H_0$
of the sum vanishes. The exact sequence of Section~\ref{sec:fox}
contributes one factor $\det(S-I)\doteq t-1$. Reduction contributes
one more for the whole sum, irrespective of the size of the support
of $\chi$. This proves the formula.

If $\chi_j=0$, the summand acts through the cyclic shift $S$.
Diagonalizing it as in Section~\ref{sec:special}, now in characteristic
zero, gives
\[
 P_j(t)\doteq \N_p\Bigl(\prod_{k=1}^n f_{a_k}g_{a_k}\Bigr)(t).
\]
Every pair contributes a norm up to a unit, and the cyclic product
commutes with the involution. The displayed product is nonzero.
\end{proof}

In the slice sum, take a nonzero $\chi$ of eigenvalue $\lambda$ or
$\lambda^{-1}$ vanishing on the invariant metabolizer $M$. The obstruction of
Section~\ref{sec:cover} makes $\Del_\chi$ a norm up to a unit.
Since $(t-1)^2$ is also such a norm, Lemma~\ref{lem:sum} and
cancellation of the factors with $\chi_j=0$ give the norm condition
on the product over $\{j:\chi_j\ne0\}$. Corollary~\ref{cor:parity}
now gives even multiplicity of every nonzero signed row on this
support. For $\lambda^{-1}$ the simultaneous change of sign of
all rows does not affect this conclusion.

To pass from the support of $\chi$ to the entire sum, write $\ell$
for the orthogonal sum of the linking forms.
Primary components for
distinct primes are orthogonal. Over the $q$-adic integers,
$T^p-1$ splits into pairwise coprime linear factors. Write
$\widetilde\lambda$ for the lift of $\lambda$ among its roots, and let
$G$ be the sum of the $\widetilde\lambda$ and
$\widetilde\lambda^{-1}$ eigenspaces in the $q$-primary part. If
$Tx=\alpha x$ and $Ty=\gamma y$, invariance gives
$(1-\alpha\gamma)\ell(x,y)=0$. The coefficient is a unit unless
$\gamma=\alpha^{-1}$. Thus $G$ is nonsingular and orthogonal to all
remaining components. The primary projections and the eigenspace
idempotents preserve $M$, so $M\cap G$ is a metabolizer in $G$.

Each summand contributes one cyclic group to each of these two
eigenspaces. Indeed, the dual of each component modulo $q$ has
dimension one by \eqref{eq:labels}. The order of each cyclic group is
$q^h$, where
\[
 h=v_q\bigl(\Delta_w(\widetilde\lambda)\bigr),
 \qquad
 \Delta_w(s)=\prod_{k=1}^n f_{a_k}(s)g_{a_k}(s).
\]
To see this, quotient the Alexander module by $T^p-1$ and project to
the chosen component. This evaluates the square presentation matrix
at the lifted root. Its determinant is nonzero since the roots of
$\Delta_w$ are positive rationals and the lifted root is a nontrivial
root of unity. Smith normal form gives the stated order. The reciprocal
components pair perfectly, and $\Delta_w$ is independent of the
ordering. In particular the same exponent $h$ works for all the
summands.

\begin{lem}\label{lem:evenrows}
In the slice sum, every nonzero signed row at $i$ occurs an even
number of times.
\end{lem}

\begin{proof}
On $V=G/qG$ use the pairing obtained by sending a linking value
$k/q^h\in\Q/\Z$ to $k\bmod q$. This is well defined and nonsingular
because the summands of $G$ have the same exponent and $\ell$ is
nonsingular there. Let $W$ be the image of $M\cap G$ in $V$.
Isotropy gives $W\subset W^\perp=L$. Via the pairing, $L$ represents
the characters supported on $G$ that vanish on $M$. In particular
$L_{\lambda^{-1}}$ represents those satisfying
$\chi(Tv)=\lambda\chi(v)$.

Fix a summand with nonzero row at $i$. If all characters represented by
$L_{\lambda^{-1}}$ vanish on it, the corresponding basis vector of
$V_\lambda$ is orthogonal to $L_{\lambda^{-1}}$. It is also
orthogonal to $L_\lambda$, so it lies in $L^\perp=W\subset L$.
It then represents a nonzero character of eigenvalue $\lambda^{-1}$
supported on this summand alone. This contradicts the parity assertion
for the support of a single character.

Thus each summand with nonzero row gives a nonzero restriction map
from $L_{\lambda^{-1}}$ to a line. If there is any such summand, put
$r=\dim_{\F_q} L_{\lambda^{-1}}>0$. Each restriction is nonzero on
exactly
\[
 \frac{q^r-q^{r-1}}{q-1}=q^{r-1}
\]
projective points. Sum the parity assertion for a fixed row over
these projective classes of characters. Each occurrence contributes
an odd number of times since $q$ is odd, proving the claim.
\end{proof}

\subsection{Removing the congruence conditions}\label{sub:primes}

Fix $i$, set $p=3$ and take sufficiently large primes $q\equiv1\pmod3$.
The condition $3x_i^2+1=0$ has exactly two solutions, corresponding
under $\lambda=(x_i-1)/(x_i+1)$ to the two primitive cube roots of
unity in $\F_q$. Impose the remaining nonvanishing and distinctness
conditions of Section~\ref{sec:special}. When $b$ is fixed, first
discard the primes dividing $b(3b^2+1)$. The only positions at which
$f_d(\lambda)g_d(\lambda)$ vanishes are then the chosen pair.

In the box of odd parameters the limiting proportion $\delta_q$ of
these residue classes satisfies
\[
 \delta_q=\frac{2}{q}\bigl(1+O_n(q^{-1})\bigr),
\]
since after choosing $x_i$ each successive free coordinate has only a
bounded number of forbidden residues. For any finite set of primes
the corresponding conditions are asymptotically independent by the
Chinese remainder theorem. Within each allowed residue class,
Lemma~\ref{lem:specialization} discards a set of density zero. Thus
for any finite set $\mathcal P$ of the chosen primes, the upper density
of tuples for which the parity conclusion fails at $i$ is at most
$\prod_{q\in\mathcal P}(1-\delta_q)$. The sum of the reciprocals of
primes congruent to $1$ modulo $3$ diverges \cite{Conrad}, so these
products tend to zero. There are only finitely many indices $i$.
Intersecting their sets of density one gives simultaneous parity for
all rows and all relations. The specialization estimates were applied
to fixed primes before enlarging $\mathcal P$.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Every integral relation among the oriented classes can be written as
a slice sum, with repetitions and concordance inverses. By
Lemma~\ref{lem:evenrows} and the preceding density argument, the map
$[K_w]\mapsto z(w)$ kills every relation, since signs of coefficients
disappear over $\F_2$.

Write $z_{i,v}$ for the coordinates of an element of the image.
For $i<j$ and $\varepsilon=\pm1$, skew symmetry gives
\[
 \sum_{v_j=\varepsilon} z_{i,v}
    =\sum_{u_i=-\varepsilon} z_{j,u}.
\]
Each relation has a coordinate supported on a single neighbor that
occurs in no other relation. These $2\binom n2$ relations are therefore
independent. Each signed single edge can be realized by interleaving
its endpoints and placing all other pairs adjacently.

For a prescribed row $v$ at $i$ with at least two nonzero entries,
put the endpoints $v_j a_j$ for $v_j\ne0$ in order on the arc from
$+a_i$ to $-a_i$. On the complementary arc put their opposites in
reverse order, followed by the remaining pairs, each adjacent. Only
the center $i$ has more than one neighbor. Each vector so obtained
has its own coordinate indexed by such a row. These vectors and the
signed single-edge vectors are independent. Their number is
\[
 2\binom n2+n\bigl(3^{n-1}-1-2(n-1)\bigr)
   =n(3^{n-1}-1)-n(n-1),
\]
attaining the upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
A topologically slice $K_w$ has zero image under the homomorphism
of Theorem~\ref{thm:C}. Since distinct indices give disjoint sets of
coordinates, each row vanishes. Thus no chords cross. The adjacent
cancellations in the introduction give the converse, including
the ribbon conclusion.
\end{proof}

As a check in small dimensions, \texttt{ranks.py} fixes the position
of $b$, enumerates the $(2n)!$ orders of the other endpoints and
performs elimination over $\F_2$. For five, seven and nine strands
the dimensions are $2$, $18$ and $92$, respectively.

\subsection{Varying one pair}\label{sub:onepair}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix $i\ne j$ and an ordering in which chords $i$ and $j$ cross.
Let $X=a_j$ vary and put
\[
 A=(a_i+1)/2,\qquad B=(a_i-1)/2.
\]
For every odd prime $p$ choose a prime $q$ dividing $A^p-B^p$.
Since $A-B=1$, the residue $\lambda=B/A$ has order exactly $p$
modulo $q$. In particular $q\ge p+1$, and $g_{a_i}(\lambda)=0$.
For sufficiently large $p$ the fixed magnitudes are distinct up to
sign modulo $q$ and avoid $0,\pm1,\pm b$. Exclude the residues
$x=X\bmod q$ in $\{0,\pm1,\pm b\}$ and the residues $\pm a_k$ for
$k\ne j$. Only the pair $\pm a_i$ is singular for this $\lambda$.
Other eigenspaces of the cover do not affect the orthogonal summand
$G$ of Section~\ref{sub:metabolizer}.

On each remaining residue class, all complete fixed pairs in
\eqref{eq:reduction} contribute norms up to units. The factor left
before applying $\N_p$ is precisely \eqref{eq:quadratic}, an
irreducible reciprocal quadratic for either choice of the eigenvalue.
By Lemmas~\ref{lem:product} and~\ref{lem:specialization}, outside a set
of density zero every nonzero character on either eigenline violates
the norm condition. If the knot were topologically slice, $M\cap G$
would be a proper subgroup of the nonsingular nonzero summand $G$.
The nonzero finite $q$-group $G/(M\cap G)$ has nonzero reduction
modulo $q$. Its dual contains an eigenvector since $T^p-1$ splits
with simple roots over $\F_q$. Extending this character by zero on
the orthogonal complement contradicts the obstruction.

The exceptional upper density is thus $O_n(1/q)$ for each fixed
choice of $p,q$. Letting $p$ grow makes this bound arbitrarily small.
Taking the finite intersection over the choices of $i$ and of the
ordering proves the theorem.
\end{proof}

\begin{cor}\label{cor:onepoly}
Theorem~\ref{thm:B} also holds with $a_j=P(T)$, where $P\in\Z[T]$
is nonconstant and takes positive odd values on a set of positive
density in the positive integers. Density is measured among the
admissible values of the parameter $T$.
\end{cor}

\begin{proof}
Use the same primes and fix $T\equiv u\pmod q$. Put $x=P(u)$ in
$\F_q$. For $\varepsilon=\pm1$ the discriminant of
\eqref{eq:quadratic} becomes
\[
 (x+\varepsilon b)P(T)-\varepsilon bx.
\]
It has a simple root over $\overline{\F}_q$ if
$\varepsilon bx/(x+\varepsilon b)$ is not a critical value of $P$.
This expression is a fractional linear automorphism in $x$. For
$q$ sufficiently large, each sign therefore costs at most
$\deg P-1$ finite critical values, each excluding at most $\deg P$
residues $u$. Including the previously excluded values of $x$ still
removes only $O_{P,n}(1/q)$ of the residues. Substitute $P(T)$
into \eqref{eq:fox} before applying Lemma~\ref{lem:specialization}
in the variable $T$. The preceding proof now applies, taking the
density limit first for fixed $p,q$ and then letting $p$ grow.
\end{proof}

For example one may restrict $a_j$ to odd squares.

\subsection{Polynomial families}\label{sub:poly}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Fix an ordering and a nonzero row at $i$. Let $J$ be its support,
put $\varepsilon_j=v_{ij}$ and consider both choices of sign in
\[
 L(T)=\pm\sum_{j\in J}\frac{\varepsilon_j}{P_j(T)}.
\]
Over $\overline{\Q}$ exclude parameters $u$ at which a magnitude
is $0,\pm1,\pm b$ or two magnitudes agree up to sign. The
positive-density hypothesis on admissible parameters ensures that
these exclusions are finite. For both choices of $L$, also require
that $1/b+L(u)$ avoid the critical values of $L$, the values
$\infty,L(\infty)$ and the images under $L$ of the zeros of all
$P_j$. This excludes only finitely many more points since $L$ is
nonconstant.

Choose an odd prime $p$, a primitive $p$th root $\xi$ and a solution
of
\[
 P_i(u)=\frac{1+\xi}{1-\xi}
\]
outside this finite set. This is possible since the right hand side
takes infinitely many values and $P_i$ is nonconstant. For each of
the two functions $L$, choose a finite preimage $\alpha$ of
$1/b+L(u)$ under $L$. Then $L'(\alpha)\ne0$ and all $P_j(\alpha)$
are nonzero.

Take a finite Galois extension of $\Q$ containing $u,\xi$ and both
preimages. By the Chebotarev density theorem \cite{Conrad}, the
reciprocals of its completely split primes have divergent sum.
Exclude finitely many primes to preserve all the stated nonvanishing
conditions and the order of $\xi$ under reduction. For each remaining
split prime $q$ choose a prime above it. Reducing there gives a
residue class $T\equiv u\pmod q$ with $\lambda=\xi\bmod q$ of
order $p$ and $g_{P_i(u)}(\lambda)=0$. The other magnitudes satisfy
the required residue conditions. The class has admissible parameters
since, up to finitely many exceptions, admissibility for positive
integers $T$ depends only on parity.

Substitute the $P_j(T)$ in the determinants and factor anew over
$E(T)$, applying Lemma~\ref{lem:specialization} directly in one
variable. The determinants remain nonzero by \eqref{eq:reduction}
and $\Delta_d(1)=1$. After removing the complete pairs in
\eqref{eq:reduction}, we have
for the first sign
\[
 R(s)=\Delta_{(b,\,(\varepsilon_jP_j(u),-\varepsilon_jP_j(T))_{j\in J})}(s).
\]
For the other sign replace every $\varepsilon_j$ by its negative.
For a list $d$ of odd length, differentiating the numerator of
$\Delta_d$ at $s=-1$ gives $\sum_k\prod_{\ell\ne k}d_\ell$.
Consequently, for a nonzero constant $c_0$ in the residue field,
\[
 R(-1)=c_0\Bigl(\prod_{j\in J}P_j(T)\Bigr)
           \left(\frac1b+L(u)-L(T)\right).
\]
This has a simple zero at the reduction of the corresponding
$\alpha$, whereas $R(1)=1$. If $R=cs^mFF^*$ over
$\overline{\F}_q(T)$, the involution fixes the coefficients and
\[
 R(1)R(-1)=(-1)^m c^2\bigl(F(1)F(-1)\bigr)^2,
\]
contradicting the simple zero. Thus both choices fail the norm test.
By Lemmas~\ref{lem:product} and~\ref{lem:specialization} and the
argument of Section~\ref{sub:onepair}, only a density-zero subset of
this class can be topologically slice. For a finite set of split
primes the proportion missing all chosen classes tends to the
product of the factors $1-1/q$. As in Section~\ref{sub:primes},
these products tend to zero. Intersect over the finitely many
orderings to conclude.
\end{proof}

\section{The five-strand family}\label{sec:five}

We prove Theorem~\ref{thm:E} for $K_b=P(3,5,-3,-5,b)$.
The last parameter may coincide with any of the first four. For $b=-3$ we cancel the first and last parameters to
obtain $(5,-3,-5)$. For $b=5$ we cancel the last two to obtain
$(3,5,-3)$. In either case the remaining opposite pair is cyclically
adjacent, so the ribbon algorithm applies
\cite[Proposition~2.1]{Lecuona}. We prove necessity by assuming that
$K_b$ is topologically slice.

\subsection{Three cyclic branched covers}

Let $m$ denote the covering degree, $q$ the character prime and
$H_Y(q)$ the $q$-primary part of $H_1(\Sigma_m(K_b);\Z)$. By the
ordinary Alexander calculation in Section~\ref{sec:special},
\[
 \Delta(s)=(2-s)(2s-1)(3-2s)(3s-2).
\]
For each pair $(m,q)$ below, $m\mid q-1$ and the four roots of
$\Delta$ are distinct modulo $q$. The decomposition in
Section~\ref{sub:metabolizer} applies. A root contributes if its
reduction is an $m$th root of unity. The valuation of $\Delta$ at
the corresponding lift is then the valuation of $2^m-1$ or
$3^m-2^m$, according to the reciprocal pair. Indeed, on factoring
$s^m-1$ over the $q$-adic integers and evaluating at the given
rational root, only one factor is a nonunit. All the denominators
are units. The third column records the residues of the two integers
in this order.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrccc@{}}
\toprule
$m$ & $q$ & Residues modulo $q^2$ & Reciprocal pairs & $H_Y(q)$\\
\midrule
16&17&$(221,238)$&$(9,2),\ (12,10)$&$\F_{17}^4$\\
3&7&$(7,19)$&$(4,2)$&$\F_7^2$\\
9&73&$(511,3184)$&$(37,2)$&$\F_{73}^2$\\
\bottomrule
\end{tabular*}
\end{center}

Take the invariant metabolizer $M$ given by
\cite[Theorem~2.3]{Miller}. On each reciprocal pair the linking
form is nonsingular and the two eigenspaces pair perfectly with
each other. The intersection of $M$ with the pair is self-annihilating
and hence has dimension one. Invariance and the distinct eigenvalues
force it to be one of the two eigenlines. Dually, exactly one character
eigenline in each pair vanishes on $M$. The possibilities for the
$16$-fold cover are therefore
\[
 (9,12),\qquad (2,12),\qquad (9,10),\qquad (2,10).
\]
For each choice, every linear combination of the two characters
vanishes on the \emph{same} metabolizer. We will use both individual
characters and sums of characters.

\subsection{Mixed characters and a determinant of order five}

Put $d=(3,5,-3,-5,b)$ and index the twist regions by
$i=0,\ldots,4$ modulo five. In this subsection we allow every odd
$b$ and any of the indicated eigenlines, without assuming sliceness
or vanishing on a metabolizer. The label calculation uses only
$\lambda^m=1$ and $\lambda\ne\pm1$. For each eigenvalue $\lambda$ take the
following nonzero solution $v_\lambda$ of \eqref{eq:labels}. Choose
the first $s$ with $g_{d_s}(\lambda)=0$, except that if
$\lambda\in\{2,10\}$ and $g_b(\lambda)=0$ we choose $s=4$.
Set $v_{\lambda,s+1}=1$ and initialize the other entries to zero.
Starting with row $s+1$, solve successively for the next entry
until a row with $g_{d_i}(\lambda)=0$ is reached. Substitution in all
five equations verifies the result for every $b\bmod q$, as checked
in \texttt{cover.py}.

Let $\Lambda$ consist of one or both of the selected eigenvalues.
For $z\in\F_q^\times$ put
\[
 y_{ik}=z\sum_{\lambda\in\Lambda}(1-\lambda)\lambda^k v_{\lambda,i},
 \qquad Y_{ik}=\zeta_q^{y_{ik}},\qquad D_{ik}=Y_{ik}/Y_{i+1,k}.
\]
Thus we choose a fixed nonzero multiple on each line, add the
characters and scale the sum by $z$. In the induced representation
of Section~\ref{sec:cover}, $\rho(x_i)=\operatorname{diag}_k(Y_{ik})S$
and $\rho(w_0)=S^2$. We use all $m$ layers, indexed by
$0\le k<m$, even if the order of an eigenvalue is smaller than $m$.
For a nonzero character choose $h\in\pi'$ with $\chi([h])\ne0$.
The diagonal matrix $\rho(\mu^{-k}h\mu^k)-I$ has a nonzero constant
in position $(k,k)$. Each coordinate vector thus lies in the image
of the first boundary map, giving $H_0=0$.

Write $\alpha_{ik}=L_{h_i+1}(D_{ik})$ and $\beta_{ik}=1-\alpha_{ik}$,
where $L_{h_i+1}$ denotes the geometric sum in \eqref{eq:fox}.
Define $5\times5$ matrices $L_k,M_k$ by specifying the entries of
row $i$ in columns $i,i+1$ and setting all other entries to zero.
In these columns the respective entries are
\[
 (\alpha_{ik},\beta_{ik})\quad\text{and}\quad
 (\beta_{ik}/Y_{ik},\alpha_{ik}/Y_{i+1,k}).
\]
Delete the common column block for $w_0$ and let
$U_k$ collect the five unknowns on layer $k$. The block row of the
resulting matrix acts by
\[
 L_kU_k+M_{k+1}U_{k+1},
\]
where on the last layer the second summand is $tM_0U_0$. Indeed,
in \eqref{eq:fox} use $D^h+L_h(D)=L_{h+1}(D)$ and
$1-L_{h+1}(D)=-DL_h(D)$. The factor
$\rho(R_i)=S^2\rho(x_{i+1})^{-1}$ multiplies the next layer's entry
by $Y_{i+1,k+1}^{-1}$, with an extra factor $t$ on returning to
layer zero.

Let $D(t)$ be the determinant of this block matrix. At $t=0$
it is block upper triangular. Thus
\[
 D(0)=A:=\prod_k\det L_k\equiv\Delta(0)^m=12^m\ne0
             \pmod{1-\zeta_q}.
\]
Indeed each $D_{ik}$ reduces to $1$, so the two entries in each
row of $L_k$ reduce to $f_{d_i}(0),g_{d_i}(0)$. This holds for
every odd $b$ and each of the primes in the table.

Deleting the column block for $w_0$ gives $S^2-I$ in the
exact sequence of Section~\ref{sec:fox}. Since
\[
 \det(I-S^2)=\det(I-S)\det(I+S)=(1-t)(1-(-1)^mt)
\]
is nonzero, the same sequence applies. As $D(0)\ne0$, the twisted
$H_1$ is torsion. Its order has a further factor $1-t$ by
Lemma~\ref{lem:reduced-divisibility}. Hence
\[
 D(t)\doteq H_m(t)\Del_\chi(t),\qquad
 H_m(t)=(1-t)^2(1+(-1)^{m-1}t).
\]
In particular $H_m$ divides $D$ in $E[t]$, since $H_m(0)=1$
and divisibility already holds in $E[t^{\pm1}]$.

\subsection{A necessary square condition}

Right multiplication of the $k$th column block by
$L_k^{-1}$ and block elimination give
\[
 D(t)=A\det\!\left(I+(-1)^{m-1}t
                   \prod_{k=0}^{m-1} M_kL_k^{-1}\right),
\]
with factors in increasing order of $k$. In fact, for
$C_k=M_kL_k^{-1}$ and $W_k=L_kU_k$ the transformed equations read
$W_k=-C_{k+1}W_{k+1}$ up to the last row, which contains $tC_0$.
Back substitution gives the formula up to cyclic permutation of the
factors, which preserves the determinant by
$\det(I+UV)=\det(I+VU)$.

We have $\det M_k=\det L_k/\prod_iY_{ik}$ and $\prod_kY_{ik}=1$,
the latter by summing the powers of each $\lambda\ne1$.
The leading term of $D$ is therefore $(-1)^{m-1}At^5$.
Comparing the constant,
leading and linear coefficients now gives
\begin{equation}\label{eq:AB}
 \begin{aligned}
 \frac{D(t)}{H_m(t)}&=A+Bt+At^2,\\
 B&=\begin{cases}3A-C&\text{if $m$ is even},\\
                  A+C&\text{if $m$ is odd},\end{cases}
 &C&=\operatorname{tr}\!\left(\prod_{k=0}^{m-1}
             M_k\operatorname{adj}(L_k)\right).
 \end{aligned}
\end{equation}
This expression for $B$ requires no inverses, so we may use it even
when a matrix $L_k$ becomes singular modulo an auxiliary prime.

Put $E=\Q(\zeta_q)$ and $E^+=\Q(\zeta_q+\zeta_q^{-1})$. The geometric
sum gives
\[
 \overline{\alpha}_{ik}=D_{ik}^{-h_i}\alpha_{ik},\qquad
 \overline{\beta}_{ik}=D_{ik}^{-h_i-1}\beta_{ik}.
\]
Since $\prod_iD_{ik}=1$, conjugation multiplies the two terms of
$\det L_k=\prod_i\alpha_{ik}+\prod_i\beta_{ik}$ by the same factor.
Taking the product over $k$ and using $\prod_kD_{ik}=1$ shows that
$A\in E^+$.

If the quadratic in \eqref{eq:AB} is a norm up to a unit, its norm
factor, after removal of a monomial, has degree one. The two roots
are $u,1/\bar u$ for some $u\in E^\times$. The equality of the two
outer coefficients gives $u/\bar u=1$, so $u\in E^+$. Consequently
\begin{equation}\label{eq:square}
 B\in E^+,\qquad \mathcal D=B^2-4A^2\ \text{is a square in }E^+.
\end{equation}
This includes a repeated root. The equality of the outer coefficients
comes from the determinant calculation and need not hold for a general
conjugate-reciprocal quadratic. Condition~\eqref{eq:square} applies to
every nonzero combination of the characters vanishing on $M$.

\subsection{A finite-field sieve}\label{sub:sieve}

Fix $\beta=b\bmod q$ to determine the labels. If $D_{4k}\ne1$, the
geometric sum depends only on $h_4\bmod q$. On the $e$ layers where
$D_{4k}=1$, replace $b$ by an indeterminate $X$ and set
$\alpha_{4k}=(1+X)/2$. Then $A,B$ have degree at most $e$ in $X$,
and $\mathcal D$ has degree at most $2e$.

To see the bound, first give each such layer its own variable.
Since $Y_{4k}=Y_{0k}$, the changes in the affected rows of $L_k$
and $M_k$ are proportional to $(1,-1)$ in the same two columns of
the full matrix. Indeed the affected rows are in block rows $k$ and $k-1$,
and both changes are confined to column block $k$.
The update has rank at most one, so multilinearity
makes the determinant affine in each variable. On setting all the
variables equal to $X$ we obtain the degree bound for $D$ and hence
for $A$ and $B$. More explicitly, the difference
$D(t)-H_m(t)(A+Bt+At^2)$ has coefficients in $E[X]$. By
Lemma~\ref{lem:reduced-divisibility} and the calculation above,
they vanish at every odd $b\equiv\beta\pmod q$, an infinite set
independent of the slice condition. They therefore vanish identically.
Only the square test requires sliceness and vanishing on $M$. Thus $e+1$ values determine each coefficient
polynomial and $2e+1$ values determine the discriminant directly.

Choose a prime $r\equiv\pm1\pmod q$ and reduce $\zeta_q$ to an
element of order $q$ in $\F_{r^2}$. The only denominators used are
powers of $2$ and differences of distinct $q$th roots of unity,
all invertible at the chosen primes. Frobenius fixes the selected
root or inverts it, so integers of $E^+$ reduce into $\F_r$.
For an actual odd $b$, the coefficients $A,B$ are algebraic integers,
as is the square root in \eqref{eq:square} if it exists. We retain
$X\in\F_r$ only when every tested $z$ gives a square in $\F_r$,
including zero.

\paragraph{Finite check 1.}
For $(m,q)=(16,17)$ take $z=1,\ldots,8$. In the first three rows
the last column lists those $\beta$ for which some common $X$ passes
all eight tests. The function \texttt{keep} in \texttt{cover.py}
computes these sets.
\begin{center}
\begin{tabular}{ccc}
\toprule
$\Lambda$ & $r$ & Remaining $b\bmod17$\\
\midrule
$(9,12)$ & 137 & $\varnothing$\\
$(2,12)$ & 103 & $14$\\
$(9,10)$ & 103 & $5$\\
$(2,10)$ & varies with $\beta$ & $5,14$ deferred\\
\bottomrule
\end{tabular}
\end{center}
For the last row the primes in order of $\beta=0,1,\ldots,16$ are
\[
 (137,137,307,103,307,-,137,409,239,67,103,103,137,307,-,67,103).
\]
In the last row every tested residue class is excluded. The two dashes refer to the
classes considered next. In all remaining cases we must still impose
\eqref{eq:square} in characteristic zero.

\subsection{The pair \texorpdfstring{$(2,10)$}{(2,10)} and the eight real embeddings}\label{sub:long}

Let $b\equiv b_0\pmod{17}$ with $b_0=-3$ or $5$. For each of the two
eigenlines the label difference in region $4$ is nonzero. The ratio
$2/10$ has order $16$ in $\F_{17}^\times$, so the two contributions
cancel on exactly one layer. Thus $e=1$. With $z=1$, interpolate
\eqref{eq:AB} at $X=1,3$ while keeping $b_0$ fixed in the labels.
We obtain $A_*=2A$ independent of $X$ and $2B=U+VX$.

\paragraph{Finite check 2.}
In the basis $\eta_j=\zeta_{17}^j+\zeta_{17}^{-j}$,
$1\le j\le8$, the coordinate rows of $A_*,U,V$ for $b_0=-3$ are
{\small
\[
\begin{gathered}
(-4,4,24,28,-4,-24,-4,32),\\
(234748,335520,64131,100775,354649,171697,28063,285210),\\
(77646,110290,19795,32783,117885,56661,8343,93856).
\end{gathered}
\]}
For $b_0=5$ the corresponding rows are
{\small
\[
\begin{gathered}
(-1008,-1836,-396,876,-672,-2832,-1812,1068),\\
(668448,1560603,1383887,591424,380915,859440,1126822,883163),\\
(-125786,-290245,-250711,-101710,-72351,-169810,-212454,-152811).
\end{gathered}
\]}
The script \texttt{cyclo.py} verifies these identities by cyclic
convolution in the integral group ring followed by reduction modulo
$1+\zeta+\cdots+\zeta^{16}$. For each prime $r$ in the next table
we repeat the sieve of Section~\ref{sub:sieve} with all eight
multiples. The only surviving $X$ is $b_0\bmod r$. Hence if
$b\ne b_0$, the Chinese remainder theorem implies $m_0=|b|\ge M$,
where we now use $M$ for the lower bound in the table. Here
$\operatorname{Nm}$ is the norm from $E^+$ to $\Q$.
\begin{center}
\small
\begin{tabular}{rcrr}
\toprule
$b_0$ & Primes $r$ & $M=17\prod r-|b_0|$ & $N=|\operatorname{Nm}(2A_*)|$\\
\midrule
$-3$&$67,101,271$&$31\,175\,566$&$2^{24}$\\
$5$&$103,101,271,373,409$&$7\,311\,541\,519\,892$&$2^{24}3^8$\\
\bottomrule
\end{tabular}
\end{center}

Suppose $m_0\ge M$. Condition~\eqref{eq:square} yields an algebraic
integer $Y\in E^+$ with $Y^2=(U+bV)^2-4A_*^2$. The product of
$E_\pm=U+bV\pm Y$ is $4A_*^2$, so both absolute norms are positive
divisors of $N^2$. Index the eight real embeddings by $i$ and set
$a_i=(A_*)_i$. The interval computation below gives
$|U_i/V_i|<10$ and $|a_i/V_i|<1$ for every $i$. Put
$D_i=|U_i+bV_i|$. The larger of the two absolute values at $i$ is
$L_i=D_i+\sqrt{D_i^2-4a_i^2}$ and the smaller is $4a_i^2/L_i$.
From $L_i\ge D_i\ge (m_0-10)|V_i|$ and $2D_i-L_i=4a_i^2/L_i$
we obtain
\[
 \left|\frac{L_i}{2m_0|V_i|}-1\right|
 \le\frac{10+2/(m_0-10)}{m_0}<\frac{11}{m_0}.
\]

Choose one of $E_+,E_-$ that attains the larger absolute value
under at most four embeddings. Let $T$ be the set of those embeddings,
$k=|T|$, and put
\[
 R_i=|V_i/a_i|,\qquad C_T=N\frac{\prod_{i\in T}R_i}
                                      {\prod_{i\notin T}R_i}.
\]
For $i\in T$ the main factor is $2|a_i|m_0R_i$.
At the other embeddings it is $2|a_i|/(m_0R_i)$, with the reciprocal
relative error factor. Multiplication gives the following bounds
for the absolute norm $d$ of the chosen element.
\begin{equation}\label{eq:bound}
 (1-11/M)^8\le \frac{d}{C_T m_0^{2k-8}}\le (1-11/M)^{-8}.
\end{equation}

\paragraph{Finite check 3.}
For $b_0=-3$ and $5$ take $(B_*,\delta)=(13000,17/1000)$ and
$(6000000,1/10000)$, respectively. Running through the
$1+8+28+56+70=163$ possible sets $T$ in each case gives
\[
 C_T<B_*^{8-2k}\quad(k<4),\qquad
 \min_{\substack{d\mid N^2\\ d>0}}|d/C_T-1|>\delta\quad(k=4).
\]
The script \texttt{realcheck.py} uses the minimal polynomial of
$\eta_1$,
\[
 s^8+s^7-7s^6-6s^5+15s^4+10s^3-10s^2-4s+1.
\]
A mesh of spacing $1/10$ on $[-2,2]$ gives eight intervals of sign
change, each bisected $105$ times. The recurrence
$\eta_{j+1}=s\eta_j-\eta_{j-1}$ with $\eta_0=2$ gives rational
interval bounds for all the conjugates. The interval for each
absolute norm $N$ contains a unique integer. There are $49$ and
$833$ positive divisors of $N^2$, respectively.

For $k<4$, \eqref{eq:bound} gives
$d<(1-11/M)^{-8}(B_*/M)^2<1$, which is impossible. For $k=4$
the inequality $(1-11/M)^8\ge1-88/M$ and \eqref{eq:bound} give
$|d/C_T-1|<200/M<\delta$, again a contradiction. Thus $b=b_0$.
The two remaining pairs are treated in Section~\ref{sec:cases}.
\section{The two remaining character pairs}\label{sec:cases}

\subsection{The pair \texorpdfstring{$(9,10)$}{(9,10)}}\label{sub:nine}
The sieve in Section~\ref{sub:sieve} leaves $b\equiv5\pmod{17}$.
In particular, the character on the $\lambda=9$ line alone must
satisfy~\eqref{eq:square}. Put $x=(b-5)/2$, so $17\mid x$.
We may take $v=(0,1,4,0,0)$. The label difference in twist region~$4$
vanishes in every layer, so we can regard the coefficients
in~\eqref{eq:AB} as polynomials in $x$.

The order of $9$ in $\F_{17}^{\times}$ is eight. Thus the two halves
of the sixteen-layer matrix have the same coefficients. The shift
by eight layers, with the wrap-around factor $t$, commutes with this
matrix and has square $tI$. After adjoining $s$ with $s^2=t$, the
shift has eigenvalues $s$ and $-s$. On the two eigenspaces the
matrix reduces to the eight-layer matrix with wrap-around factors
$s$ and $-s$, respectively. Hence
\[
 D_{16}(t)=D_8(s)D_8(-s),\qquad H_{16}(t)=H_8(s)H_8(-s).
\]
For $m=8$ the same labels define a nonzero character since
$9^8=1$ in $\F_{17}$. Lemma~\ref{lem:reduced-divisibility}
and the calculation of $D(0)$ apply at this degree as well.
Multiplying the two quadratics in~\eqref{eq:AB} gives
\[
 A_{16}=A_8^2,\qquad B_{16}=2A_8^2-B_8^2,\qquad
 \mathcal D_{16}=B_8^2\mathcal D_8.
\]
We impose the square condition only on the sixteen-fold cover.
No choice of metabolizer on the eight-fold cover is needed.

\paragraph{Finite check 4.}
Index the real embeddings by the restrictions of
$\zeta_q\mapsto\exp(2\pi\mathrm i j/q)$. In the following table
$(+,d)$ means that the polynomial in $u$ has degree $d$ and that
all coefficients from degree $0$ through degree $d$ are strictly
positive. The notation $(-,d)$ has the corresponding meaning for
negative coefficients. We take $u\ge0$.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Substitution & $j$ & $2A_8+B_8$ & $2A_8-B_8$ & $B_8$\\
\midrule
$x=1000+u$  & 1 & $(+,7)$ & $(+,8)$ & $(-,8)$\\
$x=-1000-u$ & 3 & $(+,7)$ & $(+,8)$ & $(-,8)$\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{cyclo.py} verifies these signs and those in
Section~\ref{sub:smaller} by the rational root isolation procedure
in Appendix~\ref{app:checks}. Since
$\mathcal D_8=-(2A_8+B_8)(2A_8-B_8)$ and $B_8\ne0$ under the indicated
embedding, $\mathcal D_{16}$ has a negative real conjugate whenever
$|x|\ge1000$. This contradicts~\eqref{eq:square}.

The remaining integers are $b=5+34k$ with $-58\le k\le58$.
For each actual $b$ we apply the sieve of Section~\ref{sub:sieve}
to the eight multiples $z=1,\ldots,8$ of the $\lambda=9$ character
on the sixteen-fold cover. After each successive prime the number
of remaining integers is as follows.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$r$ & 103 & 137 & 239 & 307 & 409 & 443 & 613\\
Remaining & 43 & 14 & 5 & 3 & 2 & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}
The sole remaining value is $b=5$.

\subsection{The pair \texorpdfstring{$(2,12)$}{(2,12)}}\label{sub:twelve}
We now have $b\equiv-3\pmod{17}$. For the rest of this section
write $x=(b+3)/2$, so again $17\mid x$. Take the $\lambda=12$
character alone, with $v=(0,0,1,4,0)$. Once more the label difference
in region~$4$ vanishes in all sixteen layers.

\paragraph{Finite check 5.}
By the degree bound of Section~\ref{sub:sieve}, the values at the
formal interpolation nodes $x=0,\ldots,16$ determine $A$ and $B$.
Computing in the cyclotomic ring and comparing coefficients gives
\[
 2A+B=-68F_7F_8,\qquad 2A-B=S^2,\qquad
 \mathcal D=68F_7F_8 S^2.
\]
Here the columns give the coefficients of the three integer polynomials.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Power of $x$ & $F_7$ & $F_8$ & $S$\\
\midrule
0&30600&528392&1048592\\
1&$-259080$&$-4508808$&$-8913168$\\
2&600008&10574408&20774544\\
3&$-634048$&$-11412032$&$-22190848$\\
4&349688&6531672&12476368\\
5&$-102034$&$-2044386$&$-3778964$\\
6&14501&336685&583202\\
7&$-748$&$-25432$&$-38148$\\
8&0&578&578\\
\bottomrule
\end{tabular}
\end{center}

For $x\le0$ we have $S(x)>0$. After the substitution $x=51+u$,
all coefficients of $F_7$ are negative and all coefficients of
$F_8$ and $S$ are positive. At $x=34$ we also have $F_7F_8<0$
and $S\ne0$. Thus~\eqref{eq:square} rules out every multiple of
$17$ with $x\ge34$. Direct evaluation gives $S(17)\ne0$.

For the remaining values we can divide $\mathcal D$ by $(2S)^2$.
By cyclicity of the Galois group and the quadratic Gauss sum, the
unique quadratic subfield of $\Q(\zeta_{17})$ is $\Q(\sqrt{17})$.
Consequently $17F_7F_8$ is a rational square or $17$ times a
rational square. For $17\mid x$ we have
\[
 F_7(x)\equiv255\pmod{289},\qquad F_8(x)\equiv15\pmod{17}.
\]
It follows that $v_{17}(17F_7F_8)=2$. This excludes the second
square class, so $17F_7F_8$ is an integer square. At $x=17$ its
residue modulo $13$ is the nonsquare $7$. It remains to exclude
$x\le-17$.

\subsection{Restrictions from the smaller covers}\label{sub:smaller}
Each of the other two covers in Section~\ref{sec:five} has one pair
of reciprocal eigenvalues at the indicated prime. In each case we
first test $v=(0,1,4,0,0)$. With $x=-17-u$ and $u\ge0$, rational
interval arithmetic gives the following coefficient signs in the
notation of Section~\ref{sub:nine}.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
$m$ & $q$ & $\lambda$ & $j$ & $2A+B$ & $2A-B$\\
\midrule
3 & 7  & 4  & 1  & $(-,2)$ & $(-,3)$\\
9 & 73 & 37 & 11 & $(+,8)$ & $(+,9)$\\
\bottomrule
\end{tabular}
\end{center}
Both rows give a real embedding with $\mathcal D<0$. Thus in
each cover the characters vanishing on the respective metabolizer
must lie on the $\lambda=2$ line. For each fixed $b\bmod q$ and
auxiliary prime $r$ we test all $X\in\F_r$ as in
Section~\ref{sub:sieve}. At each step we intersect the surviving
residue classes with those from the preceding steps for that $q$.
\begin{center}
\begin{tabular}{@{}rcrl@{}}
\toprule
$q$ & Multipliers $z$ & $r$ & Remaining $b\bmod q$\\
\midrule
7  & $1,2,3$    & 29  & $1,3,4,5$\\
   &            & 43  & $4,5$\\
73 & $1,3,5,11$ & 293 & $5,17,29,48,64,70$\\
   &            & 439 & $5,70$\\
\bottomrule
\end{tabular}
\end{center}
It follows that both $x\bmod7$ and $x\bmod73$ belong to $\{0,4\}$.
The two line choices are independent. We require no compatibility
between the metabolizers of the two covers.

\subsection{The square class of \texorpdfstring{$F_8$}{F8}}
For odd $x$, reduction modulo $8$ gives $17F_7F_8\equiv3$, so $x$
is even. In that case $F_8\equiv8(1+x)\pmod{64}$ and $v_2(F_8)=3$.
An odd prime occurring to odd order in $F_8(x)$ differs from $17$
and must divide $F_7(x)$, since $17F_7(x)F_8(x)$ is a square.
It therefore divides the resultant. The Sylvester determinant gives
\[
 \bigl|\operatorname{Res}(F_7,F_8)\bigr|=2^{31}17^6 P Q,
 \qquad
 \begin{aligned}
 P&=1188197,\\
 Q&=22922677963883506134251368039 .
 \end{aligned}
\]
Both $P$ and $Q$ are prime by Appendix~\ref{app:checks}. Since
$F_8(x)>0$ for $x<0$, we have
\[
 F_8(x)=2P^iQ^j y^2,\qquad i,j\in\{0,1\},\qquad y\in\Z .
\]
For the two permitted residues of $x$ modulo each $\ell$ we obtain
the following values of $2F_8$ modulo $\ell$ and Legendre symbols.
\begin{center}
\begin{tabular}{@{}rcccc@{}}
\toprule
$\ell$ & $2F_8(0)$ & $2F_8(4)$ & $(P/\ell)$ & $(Q/\ell)$\\
\midrule
7 & 1 & 2 & $-1$ & $+1$\\
73 & 36 & 27 & $+1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
In each row the two values are nonzero squares. The first row
forces $i=0$ and the second forces $j=0$. Hence $F_8=2y^2$.
As $v_2(F_8)=3$, the integer $F_8/8=(y/2)^2$ is an odd square.
Reducing it modulo $8$ gives $1+x\equiv1\pmod8$, so $8\mid x$.

\subsection{A bound from consecutive squares}
Set
\[
 J=544x^4-11968x^3+26792x^2-372640x-5784105.
\]
Expanding gives
\[
 \begin{aligned}
 E_0&=2J^2-1024F_8\\
    &=248647511808x^3-352978019232x^2\\
    &\quad+8626172568192x+66911200228642 .
 \end{aligned}
\]
Put $B_0=150000000$. After substituting $x=-B_0-u$, each of
$J$, $-E_0$ and $E_0+4J+2$ has positive constant term and all
other coefficients nonnegative. Thus for $x\le-B_0$ we would have
\[
 J>0,\qquad J^2<512F_8=(32y)^2<(J+1)^2,
\]
which is impossible.

\paragraph{Finite check 6.}
The conditions modulo $8,17,7,73$ combine to give
\[
 x\bmod69496\in\{0,19856,47600,67456\}.
\]
For each such residue $a$, start at $a-69496$ and subtract $69496$
repeatedly until the next value is less than $-B_0$. This checks
$8\,634$ negative integers, allowing the endpoint $-B_0$ even
though it is covered by the preceding bound. For each $x$ the
script \texttt{intcheck.py} computes the integer square root
$h=\lfloor\sqrt{F_8(x)/2}\rfloor$. In every case $2h^2\ne F_8(x)$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:E}]
The pair $(2,12)$ leaves only $x=0$, or $b=-3$. The pair $(9,10)$
leaves only $b=5$. Together with Sections~\ref{sub:sieve}
and~\ref{sub:long}, this exhausts the four choices of character
lines. The ribbon constructions in Section~\ref{sec:five} realize
both values.
\end{proof}
\section{Finiteness with two fixed magnitudes}\label{sec:finite}

Fix $a,c$ as in Theorem~\ref{thm:F}. We use the $16$-fold cover
with $q=17$ and write $E=\Q(\zeta_{17})$. The crucial point is that
the character labels and a reduction of the discriminant can both
be held fixed as $a,c$ vary in the indicated progressions.

\subsection{Reduction of the character data}
Since $1751=17\cdot103$, the equations \eqref{eq:labels} modulo $17$
are unchanged from the case $(a,c)=(3,5)$ at the same $b$.
Here and below we use $d=(a,c,-a,-c,b)$ in the five-box
matrices, retaining the normalization of Section~\ref{sec:five}.
The four eigenvalues are $9,2,12,10$. Each corresponding primary
summand is cyclic and nonzero, but its order may now exceed $17$.
For a topologically slice knot, the argument of
Section~\ref{sub:metabolizer} gives a self-annihilating proper
subgroup on each reciprocal pair. The quotient of that pair by
this subgroup is a nontrivial finite $17$-group, hence has a
nonzero character to $\F_{17}$. Extend by zero on the other summands.
The annihilator of the metabolizer is $T$-stable. Since $T^{16}-1$
splits with simple roots over $\F_{17}$, each eigencomponent of the
character still annihilates the metabolizer. At least one component
is nonzero, and both lines may be available. Equations \eqref{eq:AB} and \eqref{eq:square} still apply,
since $A$ has the same nonzero reduction modulo $1-\zeta_{17}$.

Fix $\beta=b\bmod17$ and use $X$ for the variable in
Section~\ref{sub:sieve}. Take the prime of $E$ given by
$\zeta_{17}\mapsto64$ in $\F_{103}$. Indeed $64$ has order $17$
modulo $103$. The labels depend only on the parameters modulo $17$.
For a nonzero label difference the geometric sum also depends only
on these residues. For zero difference the corresponding entry is
linear in the parameter and reduces using its class modulo $103$.
Thus for each chosen character the reduction of its discriminant
polynomial in $X$ agrees with that computed for $(3,5)$.
We shall use either one such polynomial or a product of three of them.

\subsection{Simple roots and the genus bound}
\paragraph{Finite check 7.}
If the line with eigenvalue $9$ or $12$ annihilates the metabolizer,
use that line with $z=1$ and put $R(X)=\mathcal D(X)$. Both labels
at the last twist region are zero, so $\beta$ does not affect this
calculation. Write $\overline R$ for reduction at the chosen prime.
The two results are
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$\lambda$ & $\deg\overline R$ &
$\deg\gcd(\overline R,\overline R')$ & Lower bound on simple roots\\
\midrule
$9$ & $31$ & $12$ & $7$\\
$12$ & $31$ & $8$ & $15$\\
\bottomrule
\end{tabular}
\end{center}
Indeed each multiple root of multiplicity $h$ accounts for
$h\le 2(h-1)$ degrees. Subtracting twice the degree of the gcd from
$31$ therefore bounds the number of simple geometric roots from below.

In the remaining case both $2$ and $10$ are available.
Use the sum of the two characters normalized as in
Section~\ref{sec:five}. Let $R$ be the product of the discriminants
for three multiples $z$ of that sum, chosen as follows.
\begin{center}
\small
\begin{tabular}{@{}ccl@{}}
\toprule
$\beta$ & Multipliers $z$ & Roots of $\overline R$ in $\F_{103}$\\
\midrule
$0$ & $1,2,4$ & $26,31,46,68,79,89$\\
$1$ & $1,2,3$ & $4,10,18,34,45,69$\\
$2$ & $1,2,5$ & $40,50,63,77,83,93$\\
$3$ & $1,2,3$ & $10,24,60,83,88,94$\\
$4$ & $2,3,4$ & $12,19,21,32,84,100$\\
$5$ & $1,2,3$ & $8,23,37,44,58,78$\\
$6$ & $1,2,3$ & $25,35,46,59,66,100$\\
$7$ & $1,3,4$ & $0,11,18,27,33,82$\\
$8$ & $1,2,3$ & $18,21,47,60,83,96$\\
$9$ & $1,2,3$ & $8,9,13,17,23,30$\\
$10$ & $1,2,3$ & $17,50,55,72,89,100$\\
$11$ & $1,2,3$ & $3,15,21,89,96,98$\\
$12$ & $1,2,3$ & $6,14,35,45,52,54$\\
$13$ & $2,3,4$ & $16,30,63,65,88,94$\\
$14$ & $1,2,3$ & $32,34,50,70,100,102$\\
$15$ & $2,3,4$ & $8,13,21,34,75,92$\\
$16$ & $1,2,3$ & $30,36,68,72,88,99$\\
\bottomrule
\end{tabular}
\end{center}
For every $\beta$, testing $0,\ldots,102$ gives two distinct roots
for each of the three reduced quadratics, with no root in common.
The script \texttt{curves.py} obtains the polynomials in both tables
by interpolation as in Section~\ref{sub:sieve}.

\begin{proof}[Proof of Theorem~\ref{thm:F}]
For each of the finitely many choices just made, $\overline R$ has at
least six simple geometric roots. Pass to a finite unramified extension
of the completion in which the residue field contains those roots.
The coefficients are integral at this prime by the geometric
sum formulas. Each simple residue root therefore lifts by Hensel's
lemma to a distinct simple root in characteristic zero, even if the
leading coefficient vanishes on reduction. In particular $R$ is not a square in $\overline E(X)$, so
$Y^2=R(X)$ is geometrically integral. Its smooth projective model
maps to the projective line with degree two and has at least six
branch points. Riemann--Hurwitz gives $2g-2\ge-4+6$, hence $g\ge2$.

By Faltings' theorem \cite{Faltings} this model has only finitely many
$E$-rational points. For each topologically slice member in this case,
\eqref{eq:square} makes $R(b)$ a square in $E$. If it is nonzero, this
gives a nonsingular affine point and thus an $E$-rational point on the
model. The roots of $R$ contribute only finitely many other values.
Taking the union over the residue classes and character choices
proves the assertion.
\end{proof}
\par\medskip\phantomsection
\clearpage
\appendix
\section{Computational verification and scope}\label{app:checks}
\small
\noindent\textcolor{accent}{\small\bfseries VERIFICATION GUIDE\quad PYTHON 3.10+\quad 17 DECEMBER 2026}
\par\medskip
\noindent
The computational supplement \texttt{SignedPretzels\_Supplement\_v1.zip}
contains the Python scripts, their reference outputs and a partial Lean
formalization. The download page and the SHA-256 digest of this version are
\begin{center}
\url{https://signed-pretzels.russethouse17.chatgpt.site}\\[3pt]
{\small\ttfamily 5e46e804a419dd9b6863f2835861e529b7c4027b8928e74dedefe7b4ec754b2e}
\end{center}
In \texttt{anc}, run \texttt{python3 verify.py} with Python~3.10 or
later. The seven checks use only the standard library and recompute
the results without reading the transcript. Coefficient lists are in
ascending order unless indicated otherwise.

\subsection{Determinants and finite fields}
The matrices in Section~\ref{sec:five} are small enough to compute
without division. With subscripts modulo five and $0\le e\le4$, expansion
along the remaining rows of a cofactor gives
\[
 (\operatorname{adj}L_k)_{i,i+e}
 =(-1)^e\prod_{j=0}^{e-1}\beta_{i+j,k}
             \prod_{j=e+1}^{4}\alpha_{i+j,k}.
\]
Multiplication by $L_k$ verifies the formula directly. For
$r\equiv-1\pmod q$ the script \texttt{cover.py} constructs $\F_{r^2}$
by adjoining a square root of the least positive nonsquare in
$\F_r$. The interpolation nodes for $\mathcal D$ are the consecutive
integers from $0$ to $2e$, where here $e$ counts the zero differences at
the last box. These nodes are distinct since $2e<r$.

As a check against the original presentation, \texttt{direct.py}
forms the uncompressed matrix from \eqref{eq:fox} in $265$ instances,
evaluates it at six values of $t$ in each case and compares all
$1{,}590$ determinants with \eqref{eq:AB} after multiplication by $H_m$.
The script \texttt{cover.py} performs another $22$ six-point
comparisons, including computations in quadratic extensions.
These comparisons test the implementation. The determinant identity
itself is proved in Section~\ref{sec:five}.

\subsection{Cyclotomic arithmetic and signs}
The script \texttt{cyclo.py} multiplies in $\Z[Z]/(Z^q-1)$ by cyclic
convolution and then reduces modulo $\Phi_q(Z)$. On the real subfield
we use $\eta_j=\zeta_q^j+\zeta_q^{-j}$, $1\le j\le(q-1)/2$, eliminating
the constant term by $1=-\sum_j\eta_j$. Define
\[
 E_0(s)=2,\quad E_1(s)=s,\quad
 E_{j+1}(s)=sE_j(s)-E_{j-1}(s).
\]
The roots of $1+\sum_{j=1}^{(q-1)/2}E_j(s)$ in decreasing order are
$2\cos(2\pi j/q)$, $1\le j\le(q-1)/2$. In the sign tests in
Sections~\ref{sub:nine} and~\ref{sub:smaller}, consecutive samples
on $[-2,2]$ at spacing $1/1024$ give as many sign changes as the degree.
We bisect each interval to width $2^{-210}$. After translating the
polynomials by the binomial formula, we enclose each coefficient with
these rational endpoints. Every nonzero coefficient has an enclosure
disjoint from zero. The separate norm estimates in
Section~\ref{sub:long} are verified by \texttt{realcheck.py}.

For comparison, with $(m,q,\lambda)=(3,7,4)$, $z=1$ and
$x=(b+3)/2$, the computation gives
\[
 \begin{aligned}
 A&=-232+504x-294x^2+49x^3,\\
 B&=-121-364x+441x^2-98x^3 .
 \end{aligned}
\]
At $b=7$ this yields $1063-3166t+1063t^2$. As a separate check,
\texttt{python3 hkl\_check.py} in \texttt{anc} constructs the group
words crossing by crossing and computes both $15\times15$ Fox
determinants directly. After division by $H_3$, it recovers the
polynomial above for $\lambda=4$ and $223-44t+223t^2$ for
$\lambda=2$, in agreement with \cite[\S11]{HKL}.

\subsection{The integer certificate}
The script \texttt{intcheck.py} computes the resultant by fraction-free
elimination. It verifies the primality of $P$ from
Section~\ref{sec:cases} and of
\[
 r_1=8177873071,\qquad r_2=1109804083429
\]
by trial division through the square root. For $R=r_1r_2$ and the
integer $Q$ in that section, modular exponentiation and the Euclidean
algorithm give
\[
 \begin{gathered}
 R\mid Q-1,\qquad R^2>Q,\qquad 2^{Q-1}\equiv1\pmod Q,\\
 \gcd(2^{(Q-1)/r_i}-1,Q)=1\qquad (i=1,2).
 \end{gathered}
\]
Thus, for every prime $\ell\mid Q$, the order of $2$ modulo $\ell$
is divisible by both $r_1$ and $r_2$. Hence
$R\mid\operatorname{ord}_{\ell}(2)\mid\ell-1$, forcing
$\ell>\sqrt Q$. This proves that $Q$ is prime.

The same script checks the square classes, the inequalities on
the unbounded ray and all $8{,}634$ integers in the final search.
The independent variable in Section~\ref{sub:nine} is $(b-5)/2$.
From Section~\ref{sub:twelve} through the end of
Section~\ref{sec:cases} it is $(b+3)/2$.

\subsection{Verification scope}
The entry point checks the cover data, the label equations and the
eigenspace dimensions. It then runs the following seven scripts. The file
\texttt{results.txt} records the output of a complete run.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Script & Calculation\\
\midrule
\texttt{ranks.py} & Row ranks for $n=2,3,4$ by full enumeration\\
\texttt{direct.py} & Direct evaluation of the original Fox matrices\\
\texttt{cover.py} & Square tests over finite fields and the residue sieves\\
\texttt{cyclo.py} & Cyclotomic identities and signs of real conjugates\\
\texttt{realcheck.py} & Norm bounds for the $163$ subsets in each case\\
\texttt{intcheck.py} & Resultant, primes, square classes and finite search\\
\texttt{curves.py} & Simple roots over finite fields in Section~\ref{sec:finite}\\
\bottomrule
\end{tabular}
\end{center}
The proofs of Theorems~\ref{thm:A}--\ref{thm:D} do not depend on the
enumeration. Theorem~\ref{thm:E} uses finite checks 1--6 and
Theorem~\ref{thm:F} uses finite check 7. The optional script \texttt{independent.py} uses SymPy to
check the printed coefficient data and compare the seventeen root
sets with the transcript.

\paragraph{Partial formalization.}
The directory \texttt{lean} contains the Lean 4.19.0 project.
Its README lists the hypotheses of the formal results. To reproduce
the checks, run the following commands in that directory.
\begin{center}
\texttt{lake update}\qquad \texttt{lake exe cache get}\qquad
\texttt{lake env python3 rebuild.py}
\end{center}
The theorem \texttt{Arcs.dimension} in the namespace \texttt{Pretzel}
computes the dimension of the span of diagram vectors. Passing to the
concordance group requires further hypotheses in \texttt{Joint.fixed}
or \texttt{Joint.varying}. The topological constructions, parts of the
specialization arguments and the applications of density and finiteness
theorems still require mathematical proofs outside Lean.

\par\bigskip
\phantomsection\pdfbookmark[1]{Use of generative AI}{aitools}
\noindent\textbf{Use of generative AI.}
OpenAI's ChatGPT assisted with developing the mathematical arguments,
writing and testing the Python and Lean code, preparing the diagrams,
and drafting, translating and revising the manuscript. The checks described above do not constitute
an end-to-end formal verification.


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{HKL}
\setlength{\itemsep}{6pt}
\bibitem[Br]{Bryant} K.~A.~Bryant,
Slice implies mutant ribbon for odd, 5-stranded pretzel knots,
\arx{1511.07009}.

\bibitem[Con]{Conrad} B.~Conrad,
\href{https://math.stanford.edu/~conrad/154Page/handouts/dirdensity.pdf}{Dirichlet density for global fields},
Math 248A, Stanford University, \S3.

\bibitem[Fa]{Faltings} G.~Faltings,
\refdoi{10.1007/BF01388432}{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern},
\emph{Invent. Math.} \textbf{73} (1983), 349--366.
\refdoi{10.1007/BF01388572}{Erratum}, \emph{Invent. Math.}
\textbf{75} (1984), 381.

\bibitem[HKL]{HKL} C.~M.~Herald, P.~Kirk and C.~Livingston,
\refdoi{10.1007/s00209-009-0548-1}{Metabelian representations,
twisted Alexander polynomials, knot slicing, and mutation},
\emph{Math. Z.} \textbf{265} (2010), 925--949. \arx{0804.1355}.

\bibitem[KL]{KL} P.~Kirk and C.~Livingston,
\refdoi{10.1016/S0040-9383(98)00039-1}{Twisted Alexander invariants,
Reidemeister torsion, and Casson--Gordon invariants},
\emph{Topology} \textbf{38} (1999), 635--661.

\bibitem[Le]{Lecuona} A.~G.~Lecuona,
\refdoi{10.2140/agt.2015.15.2133}{On the slice-ribbon conjecture for pretzel knots},
\emph{Algebr. Geom. Topol.} \textbf{15} (2015), 2133--2173.
\arx{1309.0550}.

\bibitem[LW]{LW} A.~G.~Lecuona and A.~Wand,
\refdoi{10.1112/blms.70271}{Fibered ribbon pretzels},
\emph{Bull. Lond. Math. Soc.} \textbf{58} (2026), e70271.
\arx{2408.03644}.

\bibitem[Mi]{Miller} A.~N.~Miller,
\refdoi{10.1142/S0218216517500419}{Distinguishing mutant pretzel knots in concordance},
\emph{J. Knot Theory Ramifications} \textbf{26} (2017), 1750041.
\arx{1502.05077}.

\bibitem[Zy]{Zywina} D.~Zywina,
\href{https://pi.math.cornell.edu/~zywina/papers/Quantitative-HIT.pdf}{Hilbert's irreducibility theorem and the larger sieve},
Theorem~1.2.
\end{thebibliography}
\end{document}